\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,xcolor,booktabs}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Matching divisor counts before and after sampling},
 pdfsubject={Local and global recognition of binary divisor sums}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf1}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\DeclareMathOperator{\Var}{Var}

\begin{document}
\begin{center}
{\fontsize{18}{22}\selectfont\bfseries Matching divisor counts before and after sampling\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
For each positive integer \(n\), a table specifies how many of its
divisors must belong to a set \(A\). If row \(6\) says \(2\), for
example, exactly two of \(1,2,3,6\) must belong to \(A\).

We construct a table that no set can match in full. Suppose we know
the whole table but need to match only certain rows. How much does
it help to know which rows before choosing \(A\)?

Draw \(n\) uniformly from the integers in \((X,2X]\). We prove that
one fixed set chosen before the draw matches row \(n\) with probability
tending to one as \(X\to\infty\). If the same set must also match
row \(n/p\) for every prime divisor \(p\) of \(n\), the best success
probability tends to \(1/e\). Requiring a match at every \(n/(pq)\)
for distinct prime divisors \(p,q\) reduces the limit to zero.
For \(n=6\), we ask for row \(6\) alone, then for rows \(6,3,2\),
and finally for rows \(6,3,2,1\).

Yet if we see \(n\) first, with probability tending to one we can
choose a single set that matches all these rows for \(n\) and the
next \(\lfloor\sqrt{\log X}\rfloor\) integers.
\end{abstract}

\section{Can the same set explain all the counts?}

Choose a set \(A\) of positive integers. For each \(n\), count how
many divisors of \(n\) belong to \(A\). Take \(A=\{2,3\}\). We write \(2\)
in row \(6\) because both elements divide \(6\), and \(1\) in row \(10\)
because only one of them divides \(10\).

Now work backwards. Could one set \(A\) give all four counts in the
last column?
\par\smallskip{\centering
\begin{tabular}{@{}rll@{}}
\toprule
\(n\) & Positive divisors of \(n\) & How many of these must belong to \(A\)?\\
\midrule
30 & \(1,2,3,5,6,10,15,30\) & \multicolumn{1}{c}{6}\\
15 & \(1,3,5,15\) & \multicolumn{1}{c}{4}\\
10 & \(1,2,5,10\) & \multicolumn{1}{c}{4}\\
 6 & \(1,2,3,6\) & \multicolumn{1}{c}{4}\\
\bottomrule
\end{tabular}
\par}\smallskip\noindent
Each of the last three rows requires all four of its divisors to
belong to \(A\). Together they force \(A\) to contain
\(1,2,3,5,6,10,15\). All seven divide \(30\). The first row allows only six.

Yet any three rows can be matched. Omit the first and take \(A\)
to be those seven integers. Omit any other row and take the union of
the two remaining lists of four divisors. They have two elements in
common, so the union contains exactly six divisors of \(30\).

The last three rows are \(30/2,30/3,30/5\). Suppose we want to match
row \(n\) and every row \(n/p\) for primes \(p\) dividing \(n\). How
much does it help to see \(n\) before choosing \(A\)?

We construct a table that no set matches in full. We know the whole
table before drawing \(n\) uniformly from the integers in \((X,2X]\).
In each case below, one set \(A\) must match all the indicated rows.
Here are the best limiting probabilities as \(X\to\infty\), with
\(p,q\) ranging over the prime divisors of \(n\).
\par\smallskip{\centering
\begin{tabular}{@{}lcc@{}}
\toprule
Rows to match & Choose \(A\) before the draw & Choose \(A\) after the draw\\
\midrule
\(n\) alone & \(1\) & \(1\)\\
Also every \(n/p\) & \(1/e\) & \(1\)\\
Also every \(n/(pq)\), \(p\ne q\) & \(0\) & \(1\)\\
\bottomrule
\end{tabular}
\par}\smallskip\noindent
The same fixed set attains all three limits in the middle column.
Even if we prepare \(\lfloor\log\log X\rfloor\) sets before the draw and
use a different one for each row, the limits stay the same.

Why \(1/e\)? Near \(X\) the fixed set misses roughly one count in
every \(T=\log\log X\). A typical \(n\) has about \(T\) distinct prime
divisors. We arrange that the number of misses among the \(n/p\)
has a Poisson limit of mean one. The chance of no misses therefore
tends to \(1/e\).

\newpage
\subsection{What each choice allows}

Write \(f\) for the indicator of \(A\), so \(f(d)=1\) if \(d\in A\)
and \(f(d)=0\) otherwise. The count that \(A\) gives at \(u\) is the
\emph{binary divisor sum}
\[
                  F_f(u)=\sum_{d\mid u} f(d).
\]
We call a table \(F:\N\to\Z\) \emph{global} if \(F=F_f\) for some
binary \(f\). Given the whole table, M\"obius inversion determines the
only possible indicator \(f\). Thus the condition is exactly
\[
        (\mu*F)(u):=\sum_{d\mid u}\mu(u/d)F(d)\in\{0,1\}
                      \quad\text{for every }u\ge1.
\]
Our question concerns how much we can learn from a sample.

Choose \(x+1\) uniformly among the integers in \((X,2X]\) and consider
the \(J\) consecutive integers \(n=x+1,\ldots,x+J\).
Write \(\omega(b)\) for the
number of distinct prime factors of \(b\), \(\Omega(b)\) for their
number with multiplicity and \(\tau(b)\) for the number of divisors.
For each \(n\) the test at \emph{depth} \(r\) asks for
\begin{equation}\label{test}
          F(n/b)\qquad (b\mid n,\ \omega(b)\le r).
\end{equation}
We call \(F(n)\) the \emph{direct count}. Taking \(r=0\) asks only for
direct counts. At \(r=1\) we may divide by any prime power, and at
\(r=2\) by products of powers of two different primes as well.

\paragraph{Before the draw.}
Knowing the table, the range and the test, prepare a nonempty list of
at most \(B\) candidate sets. Let \(\mathcal L\) be the list of their
indicators. A request at \(u\) succeeds if some \(f\in\mathcal L\) gives
\(\lvert F_f(u)-F(u)\rvert\le B\). The choice of \(f\) may vary
with \(u\). Let \(P_r(J)\) be the supremum over such lists of the
probability that every request in \eqref{test} succeeds.

\paragraph{After the draw.}
The table \emph{passes} at length \(W\) and depth \(r\) if, after
seeing \(x\), we can choose a single set \(A\) whose indicator \(f\) gives
\(F_f(n/b)=F(n/b)\) for all the requests in \eqref{test} with \(J=W\).
Here we require exact agreement throughout.

With \(T=\log\log X\), using natural logarithms, put
\[
        s=\lfloor T^{2/3}\rfloor,\qquad
        \delta_s=e^{-T}\frac{T^{s-1}}{(s-1)!}.
\]
Near \(X\) a proportion asymptotic to \(\delta_s\) of the integers have
exactly \(s\) distinct prime factors \cite[p.~2]{goudout}. This sets
the scale on which a distant interval can reveal a particular entry
\(F(d)\). Whenever the interval contains \(db\) with \(\omega(b)=s\),
the test at depth \(s\) asks for that entry.

\begin{theorem}\label{short}
Let \(\psi(T)\to\infty\) and \(B=B(X)\ge1\) with \(\log B=o(T)\).
For these functions there is a fixed nonglobal table \(F\) with
\(\lceil\tau(u)/2\rceil\le F(u)\le\tau(u)\) for all \(u\) and
\(\sum_{u\ge1}F(u)2^{-u}\) a nonintegral dyadic rational, satisfying
both of the following.

\smallskip
\noindent\textup{(i) After the draw.}
With probability tending to one, the table passes at depth \(s\) and
length
\begin{equation}\label{win}
               W=\max\{1,\lfloor\delta_s^{-1}\exp(-s\psi(T))\rfloor\}.
\end{equation}

\noindent\textup{(ii) Before the draw.}
With \(B\) as both the list size bound and the allowed error per
count, uniformly in integers \(J\ge1\), with \(y_+=\max(y,0)\),
\begin{equation}\label{bad}
   P_0(J)=(1-J/T)_++o(1),\qquad
   P_1(J)=e^{-J}+o(1),\qquad P_2(J)=o(1).
\end{equation}
These formulas also hold if only squarefree \(b\) are used.
The single set \(A_0=\{d:\Omega(d)\text{ is even}\}\) attains all
three asymptotics with zero error.
\end{theorem}

We may prescribe any list size growing more slowly than every positive
power of \(\log X\). The table can depend on this choice, but it is
fixed across all sampling scales. For instance, taking \(B=2^{T/\log T}\)
gives one table that works even for \(2^{T^\alpha}\) sets with
error \(2^{T^\alpha}\) per count, for every fixed \(0<\alpha<1\).
The same table works with the shorter lists on page~1 and no
tolerance, since the single set giving the lower bound is exact
whenever it succeeds.

For direct counts alone the
best probability tends to one half at
\(J=\lfloor T/2\rfloor\) and to zero at \(J=\lfloor T\rfloor\).
Once we know the starting point, we can match every interval of
\(\lfloor\sqrt X\rfloor+1\) direct counts exactly.
This last fact has a short proof for any table in the stated range
(Proposition~\ref{direct}). The difficulty in (i) is making those
choices consistent with all the quotients.

\begin{theorem}\label{long}
At depth \(s\) and every length \(W\ge T(\log T)^4/\delta_s\), the
probability of passing tends to zero for each fixed nonglobal table.
A global table passes everywhere.
\end{theorem}

To compare the two lengths, take \(\psi(T)=\log\log T\).
Stirling's formula gives
\begin{equation}\label{stirl}
          \log(1/\delta_s)=T-\tfrac13s\log T-s+O(\log T).
\end{equation}
Consequently at \(W=\lfloor\exp(T-cs\log T)\rfloor\) every fixed
nonglobal table fails with probability tending to one for \(c\le1/3\),
including equality because of the term \(-s\). The table in
Theorem~\ref{short} for this choice of \(\psi\) passes with probability
tending to one for every fixed \(c>1/3\). In particular, its admissible
length eventually exceeds \((\log X)^{1-\varepsilon}\) for each fixed
\(0<\varepsilon<1\). These results
determine the first correction to the logarithm of the length.
They leave open a finer transition near \(1/\delta_s\).

\subsection{Why impose all these conditions on one table?}

A similar distinction arises in graph colouring. Ask for a red and
a blue endpoint on each edge. For any \(k\) and \(\varepsilon>0\),
Erd\H{o}s \cite[pp.~283, 288]{graph} constructed graphs in which any
\(k\) edges form a forest, yet every cut contains at most a fraction
\((1+\varepsilon)/2\) of all edges. We can two-colour
the forest after seeing the edges. A colouring chosen beforehand succeeds
on \(k\) uniformly sampled distinct edges with probability at most
\(((1+\varepsilon)/2)^k\), since the successful edges form a cut.
In our problem divisibility specifies every row and which other rows
we must inspect with it. Moreover, in our example one fixed set gets almost every
individual row right.

There is an easy way to pass short windows at depth \(s\). Use the
counts from \(A_0\) and change just the count at \(4\) from two to
three. The counts at \(1\) and \(2\) are both one. Hence any set \(A\)
giving these counts must contain \(1\) and omit \(2\). It cannot
contain all three divisors of \(4\). Still, \(A_0\) works unless some \(4b\)
with \(\omega(b)\le s\) occurs in the window. For \(W=o(1/\delta_s)\)
this has probability \(O(W\delta_s)=o(1)\).
Indeed, Goudout's uniform density formula \cite[p.~2]{goudout} at
scale \(X/4\) gives \(O(X\delta_s)\) possible multipliers in
\((X/4,3X/4]\). Summing the estimates for \(1\le k\le s\) costs a
bounded factor since the ratio of consecutive factorial terms going
down from \(s\) is \(O(s/T)\). Each multiplier affects at most \(W\)
starts. But \(A_0\) predicts every direct count beyond \(4\)
exactly, so this example misses \eqref{bad} entirely.

The dyadic constraint comes from the geometric series identity
\begin{equation}\label{mersenne}
      \sum_{u\ge1}\frac{F_f(u)}{2^u}=\sum_{d\ge1}\frac{f(d)}{2^d-1}.
\end{equation}
Erd\H{o}s asked whether every infinite selection on the right gives
an irrational number \cite[p.~105]{erdos}. A finite selection has odd
reduced denominator. A global table with a nonintegral dyadic sum
would therefore give a counterexample. Theorem~\ref{short} shows how
far one can get by allowing the set to vary from window to window.

\subsection{Building the table}

Start with the counts from \(A_0\). We change about one
count in every \(T\) near \(X\) to obtain the dyadic sum. At the changed
positions we have enough freedom to make almost all the new counts
hard for any given list to predict. We space these positions regularly
over short distances, so a direct window of length \(J\le T\) has
about \(J/T\) chance of encountering one.

Prime quotients probe the table at widely separated positions.
We restart the regular pattern independently in different blocks.
This is how we obtain the Poisson law on page~1. In fact the numbers
of misses at the prime quotients of any fixed number of consecutive
integers converge jointly to independent Poisson variables of mean one.
Dividing by pairs of primes gives about \(T^2/2\) chances per integer
and typically about \(T/2\) misses. Section~\ref{quotients} shows how to
fix one arrangement that works at every scale.

After the draw, we can exploit the divisors of an integer with many
prime factors to correct a large array of related counts at once
(Section~\ref{inter}). Sections~\ref{few} and~\ref{assign} show why the
few integers without this freedom almost never require an adjustment
anywhere in the window.

\section{What an interval can reveal}

\subsection{Direct counts alone}

The following guarantee for direct counts holds for every starting
point. It explains why we also inspect quotients.

\begin{proposition}\label{direct}
Let \(G\) be any integer table with
\(\lceil\tau(u)/2\rceil\le G(u)\le\tau(u)\). For every integer
\(x\ge1\), one set \(A\) gives the counts \(G(u)\) throughout
\[
                 x+1\le u\le x+1+\lfloor\sqrt x\rfloor .
\]
For infinitely many \(x\), adding one more row invalidates the
guarantee for this class of tables.
\end{proposition}
\begin{proof}
Start with \(A=\{1,\ldots,a\}\), where \(a=\lfloor\sqrt x\rfloor\).
For each row \(u\), every divisor \(d\in A\) has a distinct partner
\(u/d>a\), so at most half the divisors are in \(A\). No divisor
larger than \(a\) can divide two rows, since their difference is at
most \(a\). For each row we can therefore add enough of its larger
divisors to \(A\) to reach \(G(u)\) without affecting any other row.

More generally, call a divisor \emph{shared} if it occurs in at least
two of a finite collection of rows. Every choice of counts in the
stated range is attainable precisely when each row \(u\) has at most
\(\lceil\tau(u)/2\rceil\) shared divisors. For sufficiency, include
all shared divisors in \(A\) and complete each row separately.
For necessity, ask for the minimum in one row and the maximum in
every other row. Then \(A\) must contain every shared divisor.

Now take \(x=a(a+1)-1\) with \(a\ge1\). The first row \(u=a(a+1)\)
is a nonsquare. Exactly half its divisors are at most \(a\), and
\(a+1\) is a further divisor. In a window of \(a+2\) rows each of
these divisors \(d\) reappears at \(u+d\), violating the criterion.
\end{proof}

\subsection{Recovering a fixed contradiction from quotients}

The analytic input for Theorem~\ref{long} is Goudout's short-interval
theorem for integers with few prime factors \cite[Theorem~2]{goudout},
developed from the method of Matom\"aki and Radziwi\l\l\
\cite[Section~1]{mr}. We need the range in which \(s/T\to0\).
For each fixed \(d\ge1\), we claim that almost every window contains
\(db\) with \(\omega(b)=s\). We may shorten the window to
\(W=\lceil T(\log T)^4/\delta_s\rceil\). Apply the cited theorem at
\(Y=X/d,\ k=s,\ h=W/(2d)\). Write \(t=\log\log Y=T+O_d(1/\log X)\).
Goudout's density is
\(\delta_k(Y)=\lambda((k-1)/t)e^{-t}t^{k-1}/(k-1)!\sim\delta_s\),
where the continuous Euler factor has \(\lambda(0)=1\). His factor
in equation (1) is
\[
        F_k(Y)=\frac{t^2}{k^2}(1-\exp(-k\log t/t))^{-1}
                  \sim\frac{T^3}{s^3\log T}\sim\frac{T}{\log T}.
\]
Thus \(5\le k\le t\) and
\(F_k(Y)(\log t)^3\le\delta_k(Y)h\le Y\) eventually. Taking his
\(\epsilon=1\) gives a positive count for almost all real starts
in \((Y,2Y]\). If the integer window fails, every real start in
\([x/d,(x+1)/d)\) fails at length \(h\), since \(1+W/2\le W\).
These intervals are disjoint and the endpoint loss is negligible.

Now fix a witness \(u\) with \((\mu*F)(u)\notin\{0,1\}\).
Apply the claim to each divisor \(d\) of \(u\). With probability tending
to one the required counts include all \(F(d)\), so no common binary
function can work. This proves Theorem~\ref{long}.

\begin{corollary}\label{compact}
Suppose \(0\le F_X(n)\le\tau(n)\) are integer tables passing the
long test of Theorem~\ref{long} with probability bounded below by a
positive constant along a sequence \(X\to\infty\). If their sums
\(\sum_n F_X(n)2^{-n}\) tend along that sequence to a rational with
even reduced denominator, that rational is an infinite subsum in
\eqref{mersenne}.
\end{corollary}
\begin{proof}
For each fixed \(u\), with probability tending to one every entry
through \(u\) is tested. Intersect this event with success.
Along a subsequence we thus have binary functions realizing prefixes
of lengths tending to infinity. Take a further subsequence on which
each binary coordinate stabilizes. The summable majorant
\(\tau(n)2^{-n}\) gives the indicated sum for the limiting function,
and its support must be infinite by the denominator.
\end{proof}

\section{Changing many counts on one divisor lattice}\label{inter}

Let \(f_0\) be the indicator of \(A_0\), the set of integers with an
even number of prime factors counted with multiplicity. Then
\[
            F_0(n):=F_{f_0}(n)=\frac{\tau(n)+\ind_{\{n\ {\rm square}\}}}{2}.
\]
Indeed the alternating sum over divisors factors into alternating
sums on the prime powers. The advantage of the parity choice is that
we can change a count while cancelling the change at a larger index.
For example, take distinct primes \(p,q\). Add \(p\) to \(A_0\) and
remove \(p^2\). The changes \(+1,-1\) cancel at \(p^2q\), while the count
at \(pq\) increases by one. To decrease the count at \(pq\) instead,
remove \(pq\) and add \(p^2q\). With many unused primes there are many
ways to do this.

Later we will do this for many indices \(n\) in one window of length
\(W\). A divisor larger than \(W\) cannot divide two of these indices.
To keep the changes separate, we reserve \(s+1\) prime factors of
\(n\) larger than \(W\). Even after dividing by a factor involving
\(s\) primes, at least one reserved prime remains. We will make sure
that every divisor we add or remove contains such a prime.

\begin{lemma}\label{interpolate}
Let \(n=\prod_{i=1}^m p_i^{e_i}\). Reserve any \(s+1\) coordinates
\(R\subseteq\{1,\ldots,m\}\). Suppose \(s\ge1\) and
\[
          m/s\to\infty,\qquad 0<g\le m/4,\qquad
                         s\log(em/s)=o(g).
\]
For sufficiently large parameters we can prescribe arbitrary integer
changes of absolute value at most \(B_0=2^{m-g}\) to the counts \(F_0(n/b)\)
for all \(b\mid n,\ \omega(b)\le s\) simultaneously by changing
\(f_0\) on divisors of \(n\) containing at least one reserved prime.
The assertion is uniform in the exponents.
\end{lemma}

\begin{proof}
A requested divisor is described by a set \(J\) of at most \(s\)
coordinates lowered from \(e_i\) to specified levels
\(0\le\alpha_i<e_i\). We include the levels in the description \(J\).
Write \(J\preceq K\) if \(K\) extends that description with the same
levels on \(J\). Process the descriptions in order of increasing size,
starting with the empty one.

\paragraph{One move.}
Use the \(2^{|J|}\) corners with levels
\(\alpha_i,\alpha_i+1\) on \(J\). On the remaining coordinates use
level one on \(R\setminus J\) and a free vector of zeros and ones
elsewhere. Flip the bits at these corners, requiring them all to be
fresh. The changes alternate in sign. Only the lower corner enters
the count at \(J\), with sign chosen by the parity of the free vector.
There are at least \(2^{m-2s-2}\) vectors of either parity.
At least one reserved coordinate lies outside \(J\) and is fixed at
level one. At any other requested divisor the changes cancel unless
its description \(K\) extends \(J\). Indeed, a coordinate of \(J\)
at a different level either excludes both corners of each pair or
admits both with opposite signs. At an extension the same sign as
at \(J\) contributes if all the extra lowered coordinates admit their
assigned levels, fixed or free.

\paragraph{Average effect.}
An absolute bound at each successive step would charge an error many
times along different chains. Instead first invert the average effect.
For a uniform vector of the required parity, admission at \(K\) has
probability
\[
 P_{KJ}=\prod_{i\in K\setminus J}w_i(\alpha_i(K)),\qquad
 w_i(u)=\begin{cases}1&u\ge1,\\0&u=0,\ i\in R,\\
                                  1/2&u=0,\ i\notin R.\end{cases}
\]
At least one unused bit remains to supply the parity. Set \(P_{KJ}=0\)
unless \(J\preceq K\). The factors multiply along each chain, and
each interval of descriptions is Boolean. The alternating binomial sum
therefore gives
\begin{equation}\label{inverse}
       (P^{-1})_{KJ}=(-1)^{|K|-|J|}P_{KJ}\quad(J\preceq K),
                 \qquad \norm{P^{-1}}_\infty\le2^s ,
\end{equation}
where the norm is maximum absolute row sum. This also holds on each
initial segment.

\paragraph{Fresh corners.}
Put \(N=\lceil 2^{s+2}B_0\rceil\), \(H=\sum_{j=0}^s\binom mj6^j\).
Suppose fewer than \(N\) moves were used per earlier description.
For a previous move to touch a possible corner at \(J\), each lowered
level in its description has at most three possibilities once its
coordinate set is fixed. On a shared coordinate two consecutive pairs
must intersect. Elsewhere the earlier pair must meet \(\{0,1\}\).
Each earlier corner excludes at most one free vector at \(J\).
Counting the \(2^j\) corners for a previous set of size \(j\), the
excluded fraction for either parity is at most
\[
          \eta=HN/2^{m-2s-2}=2^{-g+o(g)},
          \qquad \log H=O(s\log(em/s))=o(g).
\]
This bound has no factor depending on the largest \(e_i\). More than
\(N\) vectors remain.

\paragraph{Rounding the average.}
For \(l\le N\) moves of the same sign, sample \(l\) distinct available
vectors uniformly without replacement. At any extension the expected
number admitted differs from \(lP_{KJ}\) by at most \(l\eta\), and the
variance is at most \(l\) by negative covariance. There are at most
\(H\) different admission tests, since a new level matters only through
whether it is zero. Chebyshev's inequality and a union bound thus
give a choice with every signed error at most
\[
                      E=N\eta+\sqrt{2HN}.
\]
The diagonal change is exact, and \(2^s E=o(B_0)\) by the assumptions,
using \(g\le m/4\) for the square root term.

Let \(r\) record the signed numbers of moves, and \(c\) the prescribed
changes. Before sampling at the next description, enter its outstanding
integer discrepancy as the proposed next entry of \(r\).
Any choice of that many fresh moves of the required sign would have
exactly this effect on the current count. Thus on the enlarged prefix
\(Pr=c-\text{errors}\), with errors only from earlier choices.
There are at most \(2^s\) such contributions per row.
Equation~\eqref{inverse} gives
\(\norm r_\infty\le2^s(B_0+2^s E)<N\). Hence enough fresh moves are
available and we can sample them as above. Induction completes the proof.
\end{proof}

\section{Constructing one table with a dyadic sum}\label{table}

The corrections must be large enough to obtain a dyadic sum and
to frustrate a list of \(B(X)\) sets. We also need each correction
small enough for Lemma~\ref{interpolate} to implement it once the
window is known. We first set the upper limits and then show how to
fit both requirements inside them.

\subsection{Where to place the changes}

We build the table once on all positive integers. We can decrease
\(\psi(T)\) to a nondecreasing function tending to infinity, bounded between
one and \(\log\log(T+16)\) for large \(T\), using the lower envelope
over the tail and truncation. This only lengthens the tested windows.
Set the function equal to one on the remaining initial interval and put
\(h(q)=\sqrt{\psi(q/10)}\).

Write \(F(u)=F_0(u)+c_u\) with nonnegative integer corrections.
Freeze \(c_u=0\) up to a sufficiently large power of two. Above it call
\(u\) weak if \(q=\omega(u)<(\log\log u)/20\), and strong otherwise.
The permitted corrections are
\[
 \begin{array}{ll}
 0\le c_u\le 2^{q-q/h(q)} & \text{if \(u\) is strong},\\
 0\le c_u\le1 &\text{if \(u,u+1\) are both weak},\\
 c_u=0&\text{otherwise}.
 \end{array}
\]
At strong sites the upper limit eventually exceeds three uniformly
and is at most \(2^{q-2}\). Since \(\tau(u)\ge2^q\), these permissions
keep \(\lceil\tau(u)/2\rceil=F_0(u)\le F(u)\le\tau(u)\), including at weak sites since \(u>1\).

The role of a weak pair is simple. A unit at \(u\) in the weighted sum
can be replaced by two units at \(u+1\). If \(u\) is weak we can
therefore skip it whenever the next site is strong. Pairs of consecutive
weak sites will have a convergent reciprocal sum, a substantial saving
when all the quotients in \eqref{test} are inspected.

\subsection{Grouping the binary places}\label{group}

Three consecutive binary digits \(1,0,1\) ending at place \(u\)
contribute \(5\cdot2^{-u}\). One correction of size five at \(u\)
can therefore replace all three. More generally a run of \(L\) bits
needs a correction of at most \(2^L-1\) at its end. A typical end near
\(Y\) can store nearly \(\log\log Y\) bits. We use fewer so that we
can also prescribe a residue of the count there.

On each dyad \((Y,2Y]\) with \(Y\) a sufficiently large power of two, set
\(t=\log\log Y\). This dyad can be sampled from several scales \(X\),
especially by division. To deal with all the relevant lists, put
\[
   B_*(t)=\sup_{t/2\le\log\log z\le 2t} B(z),\qquad
   H=2\lceil t^2 B_*(t)\rceil,\qquad U=H^2 .
\]
The supremum is finite for large \(t\) and \(\log B_*(t)=o(t)\)
by the hypothesis of Theorem~\ref{short}. We will prescribe counts
modulo \(U\). Section~\ref{advance} shows that one candidate set can
predict at most \(O(Y/H)\) of the prescribed counts to within \(H\).
Whenever \(t=T+O(1)\), we have
\begin{equation}\label{listmargin}
                B(X)/H\le 1/(2t^2)\ll 1/T^2 .
\end{equation}
Thus an entire list can predict only \(O(Y/T^2)\) of the roughly
\(Y/T\) prescribed counts.

To pay for the modulus, shorten the runs by \(\log_2 U\) binary
places, where \(\log_2\) denotes the base-two logarithm. Take
\[
 L=\left\lfloor t-5t^{7/8}-4t/h(t/2)-\log_2 U\right\rfloor\sim t .
\]
The last term is \(o(t)\), so the spacing still gives the direct
probability in \eqref{bad}.

If we always ended the runs at \(Y+L,Y+2L,\ldots\), then for even
\(L\) no odd integer could meet such an end anywhere among its
quotients in this dyad. We need regular spacing for nearby counts
without imposing a common residue on distant quotients.

Partition the dyad into blocks of \(\lfloor\sqrt Y\rfloor\) consecutive
sites, allowing a shorter last block. In each block choose a residue
modulo \(L\). Call every site in that class a \emph{scheduled end}.
Place a full run of length \(L\) at each scheduled end for which the
entire run lies in the block. Leave the initial and final fragments as
singles. For the moment the residues are arbitrary. We will choose them
independently and uniformly in Section~\ref{quotients} and then fix them.

Retain a full run if its last site
\(u\) satisfies
\begin{equation}\label{normal}
             |\omega(u)-t|\le t^{7/8},\qquad
             \Omega(u)-\omega(u)\le t^{2/3}.
\end{equation}
Split the other full runs into singles. The incomplete fragments
cost \(O(L\sqrt Y)\) sites in all.
At most \(O(Y/t^5)\) sites are singles. Here are details of the estimate.
Counting distinct primes only through \(Y^{1/40}\) loses at most 41.
The truncated count, centered at the sum of their reciprocals
\(t+O(1)\) by Mertens' theorem \cite{mertens}, has sixteenth moment
\(O(t^8)\). Indeed expansion and counting multiples replace the
divisibility indicators by independent Bernoulli variables of means
\(1/p\) with total error \(O(Y^{-1+16/40})\) in the average.
In a surviving term each prime occurs at least twice, and a centered
factor of multiplicity at least two costs \(O(1/p)\) in expectation.
Also the mean of \((3/2)^{\Omega-\omega}\) is bounded. Expand this
multiplicative function as a divisor sum with nonnegative coefficients
by successive differences at prime powers. The local factor of the
reciprocal-weighted coefficient sum is \(1+O(1/p^2)\), since the first
difference vanishes at \(p\). Markov's inequality now gives \(O(Y/t^6)\)
failures of \eqref{normal}, each costing at most \(L\) sites.

At any retained end the permitted correction is at least
\(M=64(L+1)U2^L\). Indeed \(t-t^{7/8}\le q\le2t\) and
\(h(q)\ge h(t/2)\), so for large \(t\)
\[
  q-q/h(q)-L-\log_2 U\ \ge\ 4t^{7/8}+2t/h(t/2)
      \ >\ \log_2(64(L+1)).
\]
Use a digit in \([0,M]\) there, and zero at earlier sites of the run.
Each single has its own binary digit. Move the digit of a weak single
followed by a strong site to that next site, doubling it. The recipient
is a single or the first site of a retained run of length at least two.
It receives at most three units in total. This works across dyad
boundaries as well. We may thus compute the real sum with the digits
in their original places.

\subsection{Fixing residues without changing the target}\label{coverage}

Fix the positions of all runs for now. The interval of possible
targets for the sum may depend on these positions. Within that interval
we can choose the target independently of the residues we prescribe
for the counts. The key is that
the next run can compensate for rounding a digit to the required
residue. This is why we prescribe residues only at ends followed
by another full retained run.

Call an end \emph{principal} if its run and the next are both retained
in the same block. At each principal end \(u\), prescribe \emph{any}
odd residue for \(F(u)\bmod U\), and require
\begin{equation}\label{fail}
                       |(\mu*F)(u)|>L .
\end{equation}
There are \((1+o(1))Y/t\) principal ends. Indeed, only \(O(Y/t^5)\)
sites are singles and only \(O(\sqrt Y)\) blocks can lose a final
end at their boundary. Thus \eqref{fail} rules out a global explanation.

\paragraph{Which digits survive?}
Fix any choices at earlier places. No transfer lands at a retained
end, and every proper divisor of \(u\) is earlier. Thus both \(F(u)\)
and \((\mu*F)(u)\) are the current digit plus a known integer.
The residue selects an arithmetic progression of step \(U\) in
\([0,M]\). Since \(U>2L+1\), condition \eqref{fail} removes at most
one member. Write \(D\) for the surviving digits. Consecutive members
of \(D\) differ by at most \(2U\), and
\(\min D\le2U\), \(\max D\ge M-2U\).

\paragraph{How much can later places supply?}
For each run ending at \(u\), use the following interval \(C_u\)
of real contributions in units of \(2^{-u}\), before transfers.
\[
 C_u=\begin{cases}
      [2U,M-2U]&\text{at a principal end},\\
      [0,M]&\text{at any other retained end},\\
      [0,1]&\text{at a single}.
     \end{cases}
\]
These intervals specify targets. The actual integer digit can lie
outside \(C_u\). Their weighted sum is a nondegenerate interval with
finite endpoints since \(M\) grows at most as a fixed power of \(\log Y\).
For a run of length \(\ell\) the width of \(2^{-u}C_u\) is at least
\[
       (2^\ell-1)2^{-u}=2^{-(u-\ell)}-2^{-u}.
\]
Summing over later runs telescopes. In units of the current place,
the interval \(I=\sum_{v>u}2^{u-v}C_v\) supplied by all later ends
(including singles) has width at least one. At a principal end the
next run alone gives width at least \((M-4U)2^{-L}>2U\).

\paragraph{Choosing the digits.}
At a principal end the translates \(d+I\) for consecutive \(d\in D\)
overlap. The first starts at or before \(2U+\min I\), and the last
ends at or beyond \(M-2U+\max I\). Consequently
\[
            [2U,M-2U]+I\ \subseteq\ \bigcup_{d\in D}(d+I).
\]
At all other ends the same inclusion with \(C_u\) on the left holds
because the available digits are consecutive integers spanning \(C_u\).
Thus, if the amount still needed in units of \(2^{-u}\) is
\(r\in C_u+I\), we can choose a digit \(d\) with \(r-d\in I\).
At the next end \(v\) the amount still needed is \(2^{v-u}(r-d)\)
in its own units, exactly the condition needed to repeat the step.

Choose a nonintegral dyadic rational in
\(\sum_{n\ge1}F_0(n)2^{-n}+\sum_u2^{-u}C_u\).
This interval is independent of the prescribed residues. For any such
prescription, subtract the first sum and choose digits successively by
the inclusion above. In the original units the endpoints of the
remaining interval tend to zero, so the digits give exactly the desired
correction. The transfers preserve its value.

\section{Predicting consecutive counts}\label{advance}

Suppose a set gives the correct counts everywhere except at multiples
of six. A window of length three avoids those multiples for three of
the six possible starts modulo six. A window of length six always meets one.
In our construction the spacing is \(L\sim T\). We choose the
residues so that any given list predicts very few of the principal
ends. Apart from a negligible proportion of starts, success will
again mean fitting between consecutive ends.

\subsection{Making the principal ends hard to predict}

For now, fix any arrangement of the runs allowed in
Section~\ref{group}. The residues we now choose specify the
\emph{values} of \(F\) at the principal ends.

In a dyad \((Y,2Y]\) recall that \(H=\sqrt U\).
Knowing \(f(d)\) for \(d\le2Y/H\) determines any direct count
\(F_f(u)\) in this dyad to within \(H\). Indeed, every omitted
divisor has a different complementary divisor below \(H\).
There are at most \(2^{2Y/H}\) possible initial strings of bits.
Increasing \(H\) shortens each string but increases the uncertainty
in the count. Taking \(H=\sqrt U\) balances
the scales \(1/H\) and \(H/U\) in the estimate below.

Choose the odd residues of \(F(u)\) independently and uniformly at
the principal ends. If \(|F_f(u)-F(u)|\le H\), the count from the
initial string must be within \(2H\) of the chosen residue modulo
\(U\). For a fixed string these necessary modular tests are
independent, even though the eventual digits depend on earlier
choices. At most \(2H+1\) of the \(U/2\) odd residues pass each
test, giving probability at most \(8/H\).

Put \(K=\lceil128Y/H\rceil\). A union bound over strings and sets
of \(K\) ends bounds the probability that any string passes at least
\(K\) tests by
\[
  2^{2Y/H}\binom{Y}{K}(8/H)^K
   \le 2^{2Y/H}(8e/128)^K=o(1).
\]
Fix a successful prescription in each dyad and realize the common
target from Section~\ref{coverage}. For the resulting fixed table,
every binary \(f\) comes within \(H\) at fewer than \(K\) principal
ends per dyad. This holds even for \(f\) chosen with full knowledge
of the table.

\subsection{Counting successful windows of direct counts}\label{periods}

Write \(S\) for the scheduled ends, \(P\) for the principal ends and
\(C=\{u:F(u)\ne F_0(u)\}\) for the actual changes. In each dyad
\begin{equation}\label{exception}
 P\subseteq S\cap C,\qquad
 \#\{u\in(Y,2Y]: u\in(S\cup C)\setminus P\}\ll Y/t^5 .
\end{equation}
To see the inclusion, recall that every principal end \(u\) is
scheduled and satisfies \eqref{normal}. At least
\(t-t^{7/8}-t^{2/3}\) primes occur in \(u\) to exponent one. Eventually
there are at least two, so \(u\) is nonsquare and \(4\mid\tau(u)\).
Thus \(F_0(u)=\tau(u)/2\) is even, while \(F(u)\) was prescribed odd.

Outside \(P\) we need only count singles, their immediate successors
for possible transfers, and the last retained end of each stretch of
consecutive retained runs in a block. Each such stretch ends before
a single or at a block boundary. There are \(O(\sqrt Y)\) blocks and
\(O(Y/t^5)\) singles, proving \eqref{exception}. In particular \(S\)
and \(C\) differ at only \(O(Y/t^5)\) sites, and there are \(O(Y/t)\)
changed counts in the dyad.

Consider \(1\le J\le\lceil T\rceil\). The windows meet a bounded
number of dyads with \(Y\asymp X\), \(t=T+o(1)\) and \(L/T\to1\).
Discard the \(O(J\sqrt X)\) starts whose windows cross a block
boundary. Within a block, exactly \((L-J)_+\) of any \(L\) consecutive
starts give windows avoiding \(S\). Each additional place in the
window rules out one more starting residue until none remains.
For \(N\) consecutive starts in this block the number is therefore
\[
                      N(1-J/L)_++O(L).
\]
The total error from incomplete periods is \(O(T\sqrt X)=o(X)\).

By \eqref{exception}, only \(O(JX/T^5)\) windows meet a scheduled end
or change outside \(P\). Of the remaining windows, those missing \(S\)
are answered exactly by \(f_0\). All others meet a principal end.
For any list as in Theorem~\ref{short}(ii), even to answer that one
question some member must come within \(B\) at that end. By
\eqref{listmargin} we have \(B\le H\) eventually. In each dyad
the entire list accounts for at most
\[
                    BJK\ll YTB/H\ll Y/T=o(Y)
\]
starts. This bound is uniform in the list.

Replacing \(L\) by \(T\) in the positive part costs \(o(1)\) uniformly
for \(J\le\lceil T\rceil\). This proves the formula for \(P_0(J)\)
in \eqref{bad} in this range. Success at any greater length implies
success on the first \(\lceil T\rceil\) rows, where the probability
already tends to zero.

\section{What division by primes reveals}\label{quotients}

We now choose where the runs start in each block.
Our aim is to count the errors made by the original set \(A_0\)
when we ask about quotients. Almost all these errors will defeat the
whole list, even when its members may share the work.

Fix positive integers \(J,k\). Write \(n_i=x+i\) for \(1\le i\le J\).
Count one question for each pair \((i,b)\) with \(b\mid n_i\) and
\(\omega(b)=k\). This counts only the new questions at depth \(k\),
with repetitions if two pairs give the same row. Let \(D_k\) count
those with \(F(n_i/b)\ne F_0(n_i/b)\). Let \(D_k(\mathcal L)\) count
those at which \emph{every} list member misses by more than \(B\).

For \(k=1\) we want to know how the errors are distributed among
the \(J\) integers. Two misses in a window of length two might both
occur at the first integer, or one might occur at each. Write \(E_i\)
for the number of errors of \(f_0\) among the questions at \(n_i\)
with \(\omega(b)=1\). Define \(E_i(\mathcal L)\) in the same way for
the list. Thus \(D_1=\sum_{i=1}^J E_i\), and similarly for the list.

\begin{proposition}\label{misses}
We can fix one arrangement of the runs such that, for each fixed
\(J\), as \(X\to\infty\),
\[
        (E_1,\ldots,E_J)\ \xrightarrow{\ \mathrm{law}\ }\
            (Z_1,\ldots,Z_J),
        \qquad Z_i\ \text{independent Poisson variables of mean one}.
\]
In particular \(D_1\) converges in law to a Poisson variable of mean \(J\).
For each fixed \(k\ge2\),
\[
                   \frac{D_k}{T^{k-1}}\ \longrightarrow\
                   \frac{J}{k!}\qquad\text{in probability}.
\]
These conclusions also hold for the list error counts, uniformly over
allowed lists containing \(f_0\). They remain true if we count only
squarefree \(b\).
\end{proposition}

For example, the probability of exactly one miss among the prime
quotients of \(n\) and exactly one among those of \(n+1\) tends to
\(e^{-2}\).

For a list omitting \(f_0\), adjoining it can only decrease the number
of misses. We allow this one extra member throughout the proof, keeping
the tolerance \(B\) unchanged.

\subsection{Separating the questions}

First restrict attention to squarefree multipliers \(b\) with
\[
                    J<b\le Z=X^{1/8}.
\]
We will count these questions at \emph{scheduled} ends, obtaining a
number \(N_k(x)\). Write \(N_{1,i}(x)\) for the contribution of
\(n_i\) to \(N_1(x)\). There are two reasons for the restriction. The
questions now fall in distinct blocks, and nearly all choices of \(k\)
prime factors of a typical \(n_i\) still qualify.

Indeed, the same \(b>J\) cannot divide two different \(n_i\).
For different \(b,b'\) the corresponding rows satisfy
\[
 \left|\frac{x+i}{b}-\frac{x+i'}{b'}\right|
 \ \ge\ \frac{X-2JZ}{Z^2}\gg X^{3/4}.
\]
Every relevant block has length \(O(\sqrt X)\). Also, for all but
\(o(X)\) starts, each \(n_i\) has \((1+o(1))T\) distinct prime factors
by the estimates in Section~\ref{group}. Only \(O_{J,k}(1)\) can be
at most \(J\) or exceed \(X^{1/(8k)}\). Any \(k\) of the others give
a permitted \(b\), so each \(n_i\) contributes
\((1+o(1))T^k/k!\) questions.

Choose the residue of each block independently and uniformly.
For a fixed start the events that the retained questions hit scheduled
ends are independent, by separation. All the rows are above \(X^{7/8}\),
so \(t=T+O(1)\) in their dyads. Each hit probability is therefore
\(1/L=(1+o(1))/T\), uniformly.

For \(k=1\) and a typical start, consider just the questions at \(n_i\).
Their hit probabilities \(p_{ij}\) have sum \(1+o(1)\) and maximum
\(O(1/T)\). Thus the probability generating function of \(N_{1,i}(x)\)
satisfies
\[
       \prod_j\big(1+p_{ij}(z-1)\big)\ \longrightarrow\ \exp(z-1).
\]
The logarithm expansion has error \(O(\sum_j p_{ij}^2)=o(1)\) on
\(|z|\le1\), so the coefficients tend to the Poisson probabilities.
Different \(i\) also use disjoint blocks. For this fixed
start the \(J\) counts are therefore independent over the random
placements. Their joint point probabilities converge to the product
of the \(J\) limiting probabilities, uniformly over typical starts.

For \(k\ge2\) the mean of \(N_k(x)\) is asymptotic to \(JT^{k-1}/k!\)
and the variance is at most the mean. Chebyshev's inequality gives
relative concentration. Averaging the event probabilities over starts
preserves both limits since the atypical starts have proportion \(o(1)\).

\subsection{Fixing one arrangement for all scales}

So far the probabilities average over both the starting integer and
the random arrangement of the runs. The table must be fixed before
any start is drawn. We show that for almost every arrangement the
fraction of starts giving each specified event has the required limit.

For \(k=1\) take the event
\[
       (N_{1,1}(x),\ldots,N_{1,J}(x))=(a_1,\ldots,a_J)
\]
for any fixed vector of nonnegative integers. For \(k\ge2\) take
\(N_k(x)>aT^{k-1}\) with \(a>0\) rational
and \(a\ne J/k!\). Let \(V\) be the fraction of starts satisfying
this event. Its expectation has the desired limit by the preceding
calculation.

The indicators for two starts are independent if they consult disjoint
blocks. A given start consults at most \(JZ\) blocks. A single block
can be consulted by at most \(O_J(\sqrt X Z)\) starts, since each
site \(u\) in that block and each pair \((i,b)\) specify at most one
start \(ub-i\). Thus each start has at most \(O_J(\sqrt X Z^2)\)
others with which its indicator can have nonzero covariance. Bounding
each covariance in absolute value by one gives
\[
                   \Var V\ll_J X^{-1/2}Z^2=X^{-1/4}.
\]
At \(X_m=m^8\) this bound is summable. Chebyshev's inequality and
the first Borel--Cantelli lemma give \(V-\E V\to0\) almost surely
along these scales. There are only countably many choices of
\(J,k\), vectors and rational thresholds. Fix one arrangement for
which all these limits hold.

For \(m^8\le X<(m+1)^8\), the integer cutoff \(\lfloor Z\rfloor\)
is still \(m\), and the range of starts changes by a proportion
\(O(1/m)\). The ratio of the two normalizations \(T^{k-1}\) tends to
one. For \(k\ge2\) use rational thresholds on either side of \(J/k!\).
This proves the limits for the scheduled counts at all scales.
We now choose a dyadic target in the interval of Section~\ref{coverage},
prescribe the residues of the \emph{values} \(F(u)\) as in
Section~\ref{advance} and realize the target.

\subsection{Which scheduled ends cause errors?}

We first keep the restriction on \(b\). A given multiplier \(b\) can
ask for a site \(u\) only in \((X/b,3X/b]\). Each such site gives
at most one start per \(i\). In these dyads \(t=T+O(1)\). Thus
Section~\ref{periods} bounds the probability that \(b\) divides some
\(n_i\) and the question encounters \(S\triangle C\) or \(S\setminus P\)
by \(O_J(1/(bT^5))\).

For a list containing \(f_0\), every question outside \(C\) succeeds.
At a principal end, \(f_0\) errs and only a successful prediction
by the list can prevent a miss. In each relevant dyad, at most
\((B+1)K\) principal ends are predictable by the list. Indeed,
\eqref{listmargin} applies since \(t=T+O(1)\), so \(B\le H\) and
\[
               (B+1)K\ll YB/H\ll Y/T^2.
\]
Thus for this \(b\) the chance of meeting even one such end is
\(O_J(1/(bT^2))\), uniformly in the list.

By Mertens' estimate \cite[formulas (13)--(15)]{mertens},
\begin{equation}\label{reciprocal}
  \sum_{\substack{b\le3X\\\omega(b)=k}}\frac1b
   \le \frac1{k!}\bigg(\sum_{p\le3X}\frac1{p-1}\bigg)^k
   \le \frac{(T+O(1))^k}{k!}.
\end{equation}
Indeed \(1/(p-1)\) sums the reciprocals of the positive powers of \(p\).
It follows that for the restricted questions the expected number of
discrepancies between scheduled hits and actual errors is
\(O_{J,k}(T^{k-2})\), for either count of errors. This bound is uniform
over lists chosen in advance. The exceptional draws themselves can
depend on the list.

\subsection{Restoring all the other questions}

It suffices to bound the extra errors of \(f_0\), since the list can
use \(f_0\). We sum over multipliers when the queried row \(u=n_i/b\)
is large and over rows when it is small. This distinction matters
because a fixed small row might be queried many times.

For \(u>\sqrt X\) the changed sites in a dyad have proportion
\(O(1/T)\), so each \(b\) contributes \(O_J(1/(bT))\) to the expected
number of errors. Among the omitted multipliers with \(\omega(b)=k\)
the reciprocal sum is \(O_{J,k}(T^{k-1})\). The \(b\le J\) cost
\(O_J(1)\). A repeated prime costs the bounded sum
\(\sum_p\sum_{a\ge2}p^{-a}\), and a squarefree \(b>Z\) has a prime
factor above \(X^{1/(8k)}\). The reciprocal sum of primes between
this cutoff and \(3X\) is bounded in terms of \(k\) by Mertens'
estimate. In either case the other \(k-1\) primes cost
\(O_k(T^{k-1})\) by \eqref{reciprocal}, with cost one for \(k=1\).

For \(u\le\sqrt X\) the number of \(b\) with \(\omega(b)=k\) and
\(X<ub\le3X\) is \(O_k(XT^{k-1}/(u\log X))\) by the fixed-\(k\)
density estimate \cite[p.~2]{goudout} at scale \(X/u\ge\sqrt X\).
Moreover
\[
                    \sum_{\substack{u\le\sqrt X\\u\in C}}1/u
                        \ll (\log X)/T .
\]
Below \(\exp(\sqrt{\log X})\) the unrestricted sum is
\(O(\sqrt{\log X})\). On each remaining dyad \(t\ge T/2-O(1)\),
so the changed sites contribute \(O(1/T)\) per dyad.

Each \(u,b\) gives at most \(J\) starts. Multiplying the last sum by
\(O_{J,k}(T^{k-1}/\log X)\) gives \(O_{J,k}(T^{k-2})\) extra errors in
expectation, as for the larger rows. Thus for \(k=1\) the expected
number of discrepancies across the whole window is \(O_J(1/T)\).
With probability tending to one no component changes, so the joint
limit transfers to both error vectors. For fixed \(k\ge2\) the expected
discrepancy is \(o(T^{k-1})\). Markov's inequality gives the result for
both totals, proving Proposition~\ref{misses}.

\paragraph{Completing the probability formulas.}
For fixed \(J\) the probability of \(J\) zeroes on the prime questions
tends to \((e^{-1})^J=e^{-J}\). Including the direct counts costs at
most \(O_J(1/T)\), since \(f_0\) alone answers them with this failure
probability. Dividing by pairs of distinct primes typically gives
about \(JT/2\) errors. Using \(f_0\) for the lower bounds and adjoining
it to any list for the upper bounds proves \eqref{bad} for fixed \(J\).
For \(J\ge J_0\) success implies success on the first \(J_0\) rows.
Taking \(J_0\) fixed and then letting it grow proves uniformity.

\subsection{When a longer list can match any table}\label{large}

With unlimited lists, all initial segments of \(\{1,\ldots,\lfloor3X\rfloor\}\),
including the empty set, suffice for exact answers. Their counts at
each row \(u\le3X\) visit every integer from zero to \(\tau(u)\).

Far fewer sets suffice with error tolerance \(B\). Fix \(\varepsilon>0\)
and let \(B=\lceil 2^{(1/2+\varepsilon)T}\rceil\). For any table with
\(0\le F(u)\le\tau(u)\), a list of \(B\) sets can answer all divisor
questions at all \(J=O(T)\) sampled integers with probability tending
to one, using a separate member for each question.

Colour the positive integers through \(3X\) independently and uniformly
with colours \(1,\ldots,B\). The \(j\)th candidate contains all integers
of colour at most \(j\). If no colour occurs more than \(B\) times among
the divisors of \(n\), the same holds for every \(u\mid n\). At \(u\)
the counts for these nested sets start at most \(B\) above zero,
increase by at most \(B\) at each step and end at \(\tau(u)\).
Thus some member answers each question to within \(B\).

By Section~\ref{group}, outside a proportion \(O(T^{-6})\) of integers
near \(X\) we have \(\Omega(n)\le(1+\varepsilon)T\) for large \(X\),
hence \(\tau(n)\le2^{(1+\varepsilon)T}\). For any such \(n\) the
probability that a colour occurs at least \(B\) times is at most
\[
           B\binom{\tau(n)}B B^{-B}
           \le B\left(\frac{e\,\tau(n)}{B^2}\right)^B
           \le B\big(e\,2^{-\varepsilon T}\big)^B .
\]
Both bounds remain negligible after summing over the \(J\) integers.
Averaging over colourings fixes the list before the draw. This leaves
a gap between the two bounds on list size.

\section{How often a quotient asks for a difficult correction}\label{few}

To prove Theorem~\ref{short}(i), we must control every index of the
longer interval in \eqref{win} and all its tested quotients. One small
quotient \(u\) can occur at many multiples. Even the crude bound on
the number of its multiples near \(X\) costs a factor \(1/u\), so we
want a convergent reciprocal sum over the difficult quotients.
For a single weak integer the sieve below gives an exponent of about
\(-0.80\) on \(\log Y\), insufficient for this purpose. Requiring two
successive weak integers doubles the saving in the exponent. Write
\(\mathcal B\) for the set of first sites of such pairs above the frozen
range.

\begin{lemma}\label{sieve}
For large \(Y\) one has
\[
       \#(\mathcal B\cap(Y,3Y])\ll Y(\log Y)^{-3/2},
                     \qquad \sum_{u\in\mathcal B}u^{-1}<\infty.
\]
For integers in \((X,3X]\) the proportions with at most \(s\) distinct
prime factors exceeding \(W\), or with more than \(10T\) distinct
prime factors in total, are respectively
\(O(T^{C}\delta_s)\) and \(O(e^{-4T})\), for an absolute \(C\).
The first bound holds also for \(\omega(n)\le s\) on \((Y,3Y]\)
for \(\sqrt X\le Y\le X\).
\end{lemma}
\begin{proof}
Here is the elementary sieve estimate we use. Put \(t=\log\log Y\).
At primes in a subset of \([3,Y^{1/t^3}]\), count hits \(V\) of
specified residue classes, \(r_p\le2\) classes per prime. For uniform
integers in \((Y,3Y]\) and \(0<z<1\),
\begin{equation}\label{thin}
      \E z^V\le\exp\Big(-(1-z)\sum_p r_p/p\Big)+O(e^{-10t}).
\end{equation}
Independently retain each hit with probability \(1-z\).
Then \(z^V\) is the conditional probability of no retained hit.
Bound it above by inclusion-exclusion through the first even order
at least \(40t\). The Chinese remainder theorem permits replacement
by independent events of probabilities \((1-z)r_p/p\) with total
error \(Y^{-1+O(1/t^2)}\), counting at most \(2^j\) classes per
prime set at order \(j\). The independent truncation error is bounded
by the next intersection sum, at most
\((e(2t+O(1))/j)^j\) by Mertens' estimate. This proves \eqref{thin}.

For a weak pair count the two classes \(0,-1\) at each prime,
using \(z=1/20\). Then \(V\le t/10+O(1)\), while the prime reciprocal
sum is \(t-3\log t+O(1)\). The upper bound for the logarithm of the
proportion is
\[
                  \big(-2(1-z)+(\log20)/10\big)t+O(\log t)
                          \le -3t/2
\]
eventually. Summing over dyads gives convergence. For the single
integer use the class zero, \(z=s/T\) and only primes above \(W\).
As \(W\le\log X\), their reciprocal sum up to \(X^{1/T^3}\)
is \(T-O(\log T)\). Hence the probability of at most \(s\) hits is at
most \(\exp(-T+s+s\log(T/s)+O(\log T))\ll T^C\delta_s\).
The same calculation works with all primes from 3 at the smaller
scales since \(t=T+O(1)\). Finally \(2^{\omega(n)}\) counts squarefree
divisors and has mean \(O(\log X)\) by counting multiples. Markov's
inequality gives the stated upper tail.
\end{proof}

\subsection{Weak quotients}
Call \(n\) a parent of \(u\) if \(n=ub\), \(\omega(b)\le s\).
Count parents in \((X,3X]\) of any \(u\in\mathcal B\).
For \(u\le\sqrt X\) the multiplier bound in Lemma~\ref{sieve}
and the reciprocal sum give \(O(XT^C\delta_s)\) parents.
For larger \(u\) sum the weak-pair estimate at scale \(X/b\)
over \(b\le3\sqrt X\). This gives
\[
    \ll Xe^{-3T/2}\sum_{\substack{b\le3\sqrt X\\\omega(b)\le s}}1/b
                 \le X\exp(-3T/2+O(s\log T)).
\]
Indeed summing arbitrary positive powers of each prime gives an
upper bound \(\sum_{j\le s}(T+O(1))^j/j!\) since
\(\sum_{p\le3\sqrt X}1/(p-1)=T+O(1)\).
Multiplying either proportion by \(W\) gives \(o(1)\).
Thus with probability tending to one no weak quotient needs a change.

\subsection{Parents with few prime factors}
Put \(R=s\psi(T)/40\). If \(m=\omega(n)\le R\) and a strong quotient
\(u\) needs a correction, then \(\log\log u\le20R\).
Thus \(u\le V=\exp(\exp(20R))\le\sqrt X\) eventually since \(R=o(T)\).
The multiplier bound again gives proportion
\[
                \ll T^C\delta_s\sum_{u\le V}1/u
                       \ll T^C\delta_s e^{20R}.
\]
Even after multiplying by \(W\) this tends to zero. Combining these
bounds with the two other exceptions in Lemma~\ref{sieve}, we can
suppose simultaneously throughout the window that each parent with
\(m\le R\) needs no changes and every other parent has
\(R<m\le10T\) with more than \(s\) primes above \(W\).

\section{One assignment throughout the window}\label{assign}

For such a remaining parent, each requested quotient has
\(m-s\le q=\omega(u)\le m\). Since \(h(q)\le\sqrt{\psi(T)}\), every
permitted correction there is at most \(2^{m-g}\), where
\(g=m/(2\sqrt{\psi(T)})\). We have \(g\le m/4\) eventually and
\[
         \frac{s\log(em/s)}g
            \ll\frac{\log(e \psi(T))}{\sqrt{\psi(T)}}\longrightarrow0
\]
by \(m/s>\psi(T)/40\) and the decrease of \(\log(er)/r\) for \(r\ge1\).
Apply Lemma~\ref{interpolate}, reserving \(s+1\) primes exceeding \(W\).

Every changed divisor now exceeds \(W\). If a change affected a
quotient of a second parent, that divisor would divide both parents
and hence their nonzero difference, which is smaller than \(W\).
We can therefore make all the changes to \(f_0\) at once. The
resulting binary function answers every request, including those
of parents needing no change. This proves Theorem~\ref{short}(i).

For the example with \(\psi(T)=\log\log T\), this same assignment thus
matches every requested count across an interval longer than
\((\log X)^{1-\varepsilon}\) for any fixed \(\varepsilon>0\), with
probability tending to one. A list chosen before the draw typically
misses at least \((\tfrac12-o(1))\log\log X\) questions at the first
integer alone, even counting only divisions by pairs of distinct primes. Seeing the
interval tells us which primes we can reserve to keep the corrections
at different integers from interfering.

\clearpage
\appendix
\section{How many binary places can one changed count affect?}

There is a further way to see the concentration of the changes.
If a positive integer \(v\) has \(a\) trailing zeros in binary, then
\(v2^{-n}\) uses no place to the right of \(n-a\). Let \(Q\) be
the reduced denominator of the chosen dyadic sum and measure the
extra places available to \(QF(n)\) compared with \(\tau(n)\) by
\[
                \Delta(n)=(v_2(\tau(n))-v_2(QF(n)))_+.
\]
For our table we have
\[
      \#\{X<n\le2X:\Delta(n)>0\}\sim X/T,\qquad
                         \sum_{X<n\le2X}\Delta(n)\sim X .
\]
Indeed \(Q\) is even, so \(\Delta(n)=0\) wherever \(F=F_0\).
At squares this holds for any count because \(\tau\) is odd. At a principal end \(F(n)\)
is odd. Every multiplicity-one prime contributes one to
\(v_2(\tau(n))\), and \(\Omega(n)\) is an upper bound. Thus
\eqref{normal} gives \(\Delta(n)=t+O(t^{7/8})\) there. By \eqref{exception} there are
only \(O(Y/t^5)\) other possible changes in the dyad.
By the moment estimates in Section~\ref{group},
\(\sum_{Y<n\le2Y}\Omega(n)^2=O(Yt^2)\), so Cauchy--Schwarz bounds
their total cost by \(o(Y)\). For an arbitrary interval \((X,2X]\)
apply this to its intersections with the scheduled dyads. In each
intersection of length \(l\) there are \(l/L+O(Y/t^5+1)\)
principal ends, since incomplete periods cost at most \(O(\sqrt Y)\)
ends across all blocks. This gives both asymptotics.

\section*{Verification}
Independent AI audits of the eight-page draft of 27 December 2026 and
the fifteen-page draft of 28 December reviewed both the mathematics
and the exposition. The joint Poisson limit, the extended list bounds
and the comparison in Section~\ref{large} were checked locally after
the second audit.

In the verification archive, \texttt{checks/check.py} checks the
opening example, Proposition~\ref{direct}, the corner changes and
inverse in Section~\ref{inter}, interval coverage and digit transfers
in Section~\ref{table}, and the window counts of Section~\ref{periods}.
It also checks joint counts for several consecutive integers
and the nested sets of Section~\ref{large} in finite examples.
From the extracted \texttt{checks/}
directory run
\begin{center}
  \texttt{python3 -I check.py | diff -u expected-output.txt -}
\end{center}

\end{document}